\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\ind}{\perp\!\!\!\perp}
\newcommand{\E}{\mathbb{E}}

\title{Independent companions of linear projections: classification in dimension three and counterexamples in dimension four}
\author{Yangfan Sun}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
Rao asked which random vectors have the property that every nonzero linear projection admits an independent nonzero linear projection. We prove that every full-dimensional solution in dimension three is, up to an invertible affine transformation, the independent product of an arbitrary one-dimensional law and a nondegenerate bivariate Gaussian law. No moments or density are assumed. With finite second moments, an extremum of a function on the sphere identifies the correct independent factor. With infinite second moment, a truncated angular measure first identifies a Gaussian plane. In dimension four we construct a full-dimensional analytic Gaussian mixture with no independent splitting and compute its entire companion relation. The construction extends to every higher dimension. We also characterize the property within two-component Gaussian mixtures with a common mean and within the class of infinitely divisible laws.

\smallskip
\noindent\textbf{Keywords.} Independent linear forms, Gaussian characterizations, Gaussian mixtures, infinitely divisible distributions.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 60E05, secondary 60E10, 60E07.
\end{abstract}

\section{The question and main results}

In Problem~2 of his Vancouver ICM address, C.~R.~Rao asked what the following property implies about the law of a random vector $X$ in $\R^p$ [1, p.~165]:
\begin{equation}
\text{for every } a\in \R^p\setminus\{0\} \text{ there is } b\in \R^p\setminus\{0\} \text{ such that } a^\top X \ind b^\top X .
\tag{R}
\end{equation}
Here $a^\top X=\sum_{j=1}^p a_j X_j$, and $\ind$ denotes statistical independence. We call $b$ a \emph{companion} of $a$. The companion may vary with $a$. Rao's candidate (2.5) allows an arbitrary block and a quadratic block in the log characteristic function. The structural question is whether a full-dimensional law must have a Gaussian block of positive dimension independent of the remaining coordinates.

A law is \emph{full-dimensional} if it gives probability one to no proper affine subspace. An \emph{independent splitting} is a representation, after an invertible affine change of coordinates, by independent vectors of positive dimensions. A Gaussian vector has Gaussian one-dimensional linear forms; its covariance is positive definite when it is nondegenerate. We denote the standard Gaussian law on $\R^k$ by $N(0,I_k)$, where $I_k$ is the identity matrix.

\begin{theorem}[Three-dimensional classification]\label{thm:3d}
A random vector $X$ in $\R^3$ satisfies (R) if and only if one of the following holds.
\begin{enumerate}
\item Its law is concentrated on a proper affine subspace, with arbitrary distribution there.
\item It is full-dimensional, and there are an invertible real matrix $T$ and a vector $c$ such that $TX+c=(Y,G)$ in distribution, where $G\sim N(0,I_2)$, $Y\ind G$, and $Y$ is an arbitrary nonconstant real random variable.
\end{enumerate}
There is no moment, density, or analyticity assumption.
\end{theorem}

\begin{theorem}[First dimension with a nonsplitting example]\label{thm:main4}
For every $p\ge 4$ there is a full-dimensional law satisfying (R) with no nontrivial independent splitting. It has a strictly positive density, covariance $I_p$, and a real analytic log characteristic function on $\R^p$. For the four-dimensional example the set of companions, up to scalar multiples, consists generically of two points. Each exceptional set of companions is one-dimensional.
\end{theorem}

The finite-second-moment proof of Theorem~\ref{thm:3d} uses an extremum on the coefficient sphere. The proof for infinite second moment uses a different extremum, after locating a fixed plane of companions by an angular measure. The converse, as well as the degenerate case, follows in Section~2. Theorem~\ref{thm:main4} gives a counterexample to the necessity of a fixed independent Gaussian block. It leaves open the classification of arbitrary four-dimensional solutions.

For two-component Gaussian mixtures with a common mean and for infinitely divisible laws we give necessary and sufficient conditions in all dimensions $p\ge 2$.

\section{Independence of projections and the two-dimensional case}

Use the Euclidean inner product $a\cdot b=a^\top b$ and its norm $\|a\|$. The characteristic function $\phi_X(x)=\E\exp(i x^\top X)$ exists for all real $x$, whether or not $X$ has moments. The uniqueness theorem for characteristic functions gives
\begin{equation}
a^\top X \ind b^\top X
\iff
\phi_X(sa+tb)=\phi_X(sa)\phi_X(tb) \quad \text{for all } s,t\in\R .
\tag{2.1}
\end{equation}
Indeed the left-hand side in the functional identity is the joint characteristic function of the two projections. The right-hand side is the characteristic function of the product of their two marginal laws. This argument applies to random vectors as well as to scalars. For $TX+c$, the form with coefficient $a$ is $(T^\top a)^\top X+a^\top c$. The map $a\mapsto T^\top a$ is bijective when $T$ is invertible, and adding constants preserves independence. This proves affine invariance of (R).

\begin{lemma}[Closedness of the companion relation]\label{lem:closed}
Suppose $a_j\to a$ and $b_j\to b$ and that the corresponding two forms are independent for every $j$. Then $a^\top X\ind b^\top X$.
\end{lemma}

\begin{proof}
For each fixed $s,t$ take the limit in (2.1), using continuity of $\phi_X$ at $sa+tb$, $sa$, and $tb$. The resulting equality holds for every $s,t$, so (2.1) gives independence.
\end{proof}

If $X$ is concentrated on a proper affine subspace, some nonzero $b$ has $b^\top X$ constant almost surely. A constant is independent of every random variable, so this $b$ works for every $a$. Conversely, a nonzero constant projection confines the support to an affine hyperplane. A scalar independent of itself must be constant: for each real $t$ its distribution function satisfies $F(t)=F(t)^2$, hence it jumps from zero to one at a single point. This also gives the one-dimensional classification.

If $X=(Y,G)$ with $Y\ind G$ and $G\sim N(0,I_k)$, $k\ge2$, consider a form $v^\top Y+u^\top G$. There is a nonzero $w$ with $w^\top u=0$ because this imposes at most one linear equation in $k$ unknowns. Then $w^\top G$ and $u^\top G$ are independent: their jointly Gaussian characteristic function factors when the cross covariance is zero. The pair $(w^\top G,u^\top G)$ is independent of $Y$, so $w^\top G$ is independent of $v^\top Y+u^\top G$. This proves the sufficiency in Theorem~\ref{thm:3d}.

\begin{proposition}[Dimension two without moment assumptions]\label{prop:2d}
A full-dimensional planar law satisfies (R) if and only if it is nondegenerate Gaussian.
\end{proposition}

\begin{proof}
Choose one pair of independent forms $U,V$. They are nonconstant by full dimension, so their coefficients cannot be proportional; otherwise a nonconstant variable would be independent of itself. We may therefore use $U,V$ as coordinates. Apply (R) to $U+V$ to obtain an independent companion $cU+dV$, $(c,d)\neq(0,0)$.

If $d=0$, $U$ is independent of $U+V$. Writing their joint characteristic function in two ways gives
\[
\phi_U(t+s)\phi_V(s)=\phi_U(t)\phi_U(s)\phi_V(s).
\]
For all sufficiently small $s$, $\phi_V(s)\neq 0$ by continuity at zero. Cancel this factor and take $t=-s$ to obtain $|\phi_U(s)|=1$. For an independent copy $U'$ this means $\E[1-\cos(s(U-U'))]=0$. Take a sequence of nonzero $s_n\to 0$. Almost surely all $s_n(U-U')$ belong to $2\pi\mathbb{Z}$; since they tend to zero they eventually vanish. Thus $U=U'$ almost surely. Independence of the two copies forces their common law to be constant, a contradiction. Applying the same argument with $U,V$ exchanged excludes $c=0$.

We use the classical Darmois--Skitovich theorem [3, Ch.~3]: if two linear forms in independent real variables are independent and each variable has a nonzero coefficient in both forms, then all those variables are Gaussian. Here the input variables are the independent $U,V$, and the coefficient rows are $(1,1)$ and $(c,d)$, with $cd\neq0$. Hence $U,V$ are nondegenerate independent Gaussians, and the inverse linear change gives a nondegenerate bivariate Gaussian $X$.

Conversely, after standardizing such a vector, choose any nonzero perpendicular direction as companion.
\end{proof}

\section{Finite second moments and Gaussian directions}

We first find Gaussian projections in arbitrary dimension. In dimension three, the tangent space to the sphere of directions is two-dimensional; this additional fact will give an independent Gaussian plane. Throughout this section, assume that $p\ge2$, that $X$ has full affine dimension and satisfies Rao's condition, and that $\E\|X\|^2<\infty$. If its covariance matrix $\Sigma$ were singular, some $a\neq0$ would satisfy $\operatorname{Var}(a^\top X)=a^\top\Sigma a=0$, putting $X$ almost surely in an affine hyperplane. Thus $\Sigma$ is positive definite. Centering and applying $\Sigma^{-1/2}$ (whitening) preserve Rao's condition, so we may suppose
\[
\E X=0,\qquad \operatorname{Cov}(X)=I_p .
\]
Independent projections now have orthogonal coefficient vectors, since $\operatorname{Cov}(a^\top X,b^\top X)=a\cdot b$. We may normalize every companion to a unit vector. Write $S^{p-1}=\{a\in\R^p:\|a\|=1\}$.

\subsection{A smooth measure of departure from Gaussianity}

Let $\phi(x)=\E e^{ix^\top X}$ and $\gamma(t)=e^{-t^2/2}$. Define
\begin{equation}
D_a(t)=\phi(ta)-\gamma(t),\qquad
F(a)=\int_0^\infty |D_a(t)|^2\,\frac{e^{-t}}{t^2}\,dt .
\tag{3.1}
\end{equation}
We define $F$ off the sphere as well, so that it can be differentiated in Euclidean coordinates. For unit $a$, $F(a)=0$ if and only if $a^\top X\sim N(0,1)$. Indeed, zero integral of a continuous nonnegative function gives $D_a(t)=0$ for $t>0$. Conjugate symmetry gives equality for $t<0$, and both characteristic functions take the value one at zero. Uniqueness of characteristic functions gives the asserted equivalence. Conjugate symmetry also gives $F(-a)=F(a)$.

\begin{lemma}\label{lem:Freg}
The function $F$ is twice continuously differentiable. For each unit $b$, $D_b(t)=o(t^2)$ as $t\to0$ and $|D_b(t)|\le Ct^2$ for all $t\in\R$.
\end{lemma}

\begin{proof}
For a centered real variable $T$, the inequality $|e^{iu}-1-iu|\le u^2/2$ gives $|\E e^{itT}-1|\le t^2\E T^2/2$. Applying this to $a^\top X$ and to a standard normal yields $D_a(t)=O(t^2)$ uniformly for $a$ in bounded sets. Differentiating the characteristic function under the expectation gives
\[
\partial_{a_j}\phi(ta)=it\,\E\bigl[X_j(e^{it a^\top X}-1)\bigr],\qquad
\partial_{a_j}\partial_{a_k}\phi(ta)=-t^2\,\E\bigl[X_jX_k e^{it a^\top X}\bigr].
\]
The subtraction of one in the first formula uses $\E X_j=0$. Near zero both expressions are $O(t^2)$ uniformly on bounded sets of $a$: for the first, use $|e^{iu}-1|\le |u|$ and Cauchy--Schwarz; for the second, $\E|X_jX_k|<\infty$. They are continuous by dominated convergence. Hence $|D_a(t)|^2$ and its first and second derivatives in $a$ are $O(t^4)$ near zero. For $t\ge1$, $D_a(t)$ is bounded, while the first and second derivatives of $\phi(ta)$ are bounded by $t\E|X_j|$ and $t^2\E|X_jX_k|$, respectively (use the first formula before subtracting one). These bounds are integrable after applying the product rule and multiplying by $e^{-t}/t^2$. Differentiation under the integral twice proves the regularity claim. Finally, for unit $b$ the first two moments of $b^\top X$ and of a standard normal coincide. Their Taylor expansions at zero therefore agree through $1-t^2/2$, giving the little-o estimate. The preceding centered-variable bound also gives the global quadratic bound.
\end{proof}

The tangent space at $a\in S^{p-1}$ is $a^\perp$. The spherical gradient $\nabla_S F(a)$ is the tangent vector whose inner product with a tangent direction gives the first directional derivative. If $b$ is a unit tangent vector, the curve $a_\theta=a\cos\theta+b\sin\theta$ is the unit-speed great circle with initial velocity $b$. The spherical Hessian, written $\operatorname{Hess}_S F(a)$, is the symmetric bilinear form whose value on $(b,b)$ is $\frac{d^2}{d\theta^2}F(a_\theta)\big|_{\theta=0}$.

\begin{lemma}[Rotation toward an independent companion]\label{lem:rotate}
For unit independent companions $a,b$,
\begin{equation}
F(a\cos\theta+b\sin\theta)\le \cos\theta\,F(a)+o(\theta^2)\qquad(\theta\to0).
\tag{3.2}
\end{equation}
Consequently
\begin{equation}
\nabla_S F(a)\cdot b=0,\qquad \operatorname{Hess}_S F(a)[b,b]\le -F(a).
\tag{3.3}
\end{equation}
\end{lemma}

\begin{proof}
Set $c=\cos\theta>0$, $d=\sin\theta$ and let $\|\cdot\|_*$ denote the $L^2$ norm for the measure $e^{-t}dt/t^2$ on $(0,\infty)$. Independence gives $\phi(t(ca+db))=\phi(cta)\phi(dtb)$, while $\gamma(t)=\gamma(ct)\gamma(dt)$ because $c^2+d^2=1$. Subtraction yields
\[
D_{ca+db}(t)=D_a(ct)\phi(dtb)+\gamma(ct)D_b(dt).
\]
Using $|\phi|\le1$ and changing variables to $u=ct$, the squared norm of the first term is at most
\[
c\int_0^\infty |D_a(u)|^2\,\frac{e^{-u/c}}{u^2}\,du\le cF(a).
\]
For the second term, $D_b(dt)/d^2\to0$ for each $t$ by Lemma~\ref{lem:Freg}, and its modulus is bounded by $Ct^2$. The square of that bound is integrable against $e^{-t}dt/t^2$, so $\|\gamma(c\cdot)D_b(d\cdot)\|_*=o(d^2)$. The triangle inequality gives $F(ca+db)\le(\sqrt{cF(a)}+o(d^2))^2=cF(a)+o(d^2)$. Since $d^2/\theta^2\to1$, this proves (3.2). Expand both sides at $\theta=0$. The two signs of $\theta$ force the linear coefficient to vanish. Dividing by $\theta^2/2$ and passing to the limit gives the Hessian inequality in (3.3).
\end{proof}

\subsection{A Gaussian direction in every hyperplane}

\begin{proposition}\label{prop:hyperplane}
Under the hypotheses of this section, each hyperplane through the origin contains a nonzero coefficient vector $a$ for which $a^\top X$ is Gaussian.
\end{proposition}

\begin{proof}
Take a minimizer $a$ of $F$ on the compact sphere and choose a unit companion $b$. If the minimum $m$ were positive, then (3.2) and $\cos\theta=1-\theta^2/2+o(\theta^2)$ would give $F(a_\theta)\le m-m\theta^2/2+o(\theta^2)<m$ for small nonzero $\theta$. Hence $F$ has a zero on the sphere.

Fix a unit normal $n$ and let $H=n^\perp$. If $F$ were positive on $H\cap S^{p-1}$, its minimum there would be some $\delta>0$. By evenness a zero of $F$ would lie in the open hemisphere $n\cdot a>0$. Choose $0<\eta<\delta$ and minimize $L(a)=F(a)+\eta\,n\cdot a$ on the closed hemisphere $n\cdot a\ge0$. At the zero of $F$, $L\le\eta$; on the boundary $L\ge\delta$. Thus a minimizer $a$ is interior. Choose its companion $b$ with sign such that $n\cdot b\le0$. For small $\theta>0$, $a_\theta$ remains inside the hemisphere and $n\cdot a_\theta\le\cos\theta\,n\cdot a$. Applying (3.2) gives
\[
L(a_\theta)-L(a)\le(\cos\theta-1)\bigl(F(a)+\eta\,n\cdot a\bigr)+o(\theta^2)<0.
\]
The coefficient in parentheses is positive because $n\cdot a>0$. This contradicts minimality, so $H$ contains a zero of $F$. Finally, invertible linear transformations of coefficient space take hyperplanes to hyperplanes. The conclusion therefore holds in the original coordinates as well.
\end{proof}

\subsection{All tangent directions at a maximizer in dimension three}

\begin{proposition}\label{prop:3dmax}
Suppose $p=3$ and the whitened $X$ is not Gaussian. If $e$ maximizes $F$ on $S^2$, then $e^\top X$ is non-Gaussian and is independent of the whole vector $P_{e^\perp}X$, where $P_{e^\perp}$ denotes Euclidean orthogonal projection.
\end{proposition}

\begin{proof}
If $F$ were identically zero on the sphere, (3.1) along every ray would give $\phi(x)=e^{-\|x\|^2/2}$ for all $x$, implying $X\sim N(0,I_3)$. Thus $F(e)>0$, its spherical gradient at $e$ vanishes, and $e^\top X$ is non-Gaussian. Use the inner product to represent $\operatorname{Hess}_S F(e)$ by a symmetric operator $H$ on the two-dimensional plane $e^\perp$, so that its quadratic form is $w\cdot Hw$. For a unit $w\in e^\perp$ and $e_t=e\cos t+w\sin t$, we will use the expansion in the ambient space $\R^3$
\begin{equation}
\nabla_S F(e_t)=tHw+o(t).
\tag{3.4}
\end{equation}
To check it, put $P_x=I-xx^\top$ for unit $x$, so $\nabla_S F(x)=P_x\nabla F(x)$. At the critical point, $\nabla F(e)=\lambda e$ for $\lambda=e\cdot\nabla F(e)$. Differentiating $P_{e_t}\nabla F(e_t)$ at zero gives $P_e\nabla^2F(e)w-\lambda w$. On the other hand, differentiating $F(e\cos t+v\sin t)$ twice at zero in any unit tangent direction $v$ gives $v^\top\nabla^2F(e)v-\lambda$. Extending this quadratic form by homogeneity and polarizing identifies its operator as $P_e\nabla^2F(e)|_{e^\perp}-\lambda I$, precisely the operator in the gradient derivative. This proves (3.4).

At least one unit companion of $e$ exists. Every such companion $b$ satisfies $b\cdot Hb\le -F(e)<0$ by (3.3), so $H\neq0$. Suppose its rank were one. Take a unit eigenvector $w$ with $Hw\neq0$, choose $t_j\downarrow0$ and choose a unit companion $b_j$ of $e_{t_j}$. By compactness a subsequence converges to a unit $b$. Passing to the limit in $e_{t_j}\cdot b_j=0$ gives $b\in e^\perp$. Passing to the limit, for every fixed $u,v\in\R$, in
\[
\phi(u e_{t_j}+v b_j)=\phi(u e_{t_j})\phi(v b_j)
\]
shows that $b$ is still a companion of $e$. By (3.3), $\nabla_S F(e_{t_j})\cdot b_j=0$. Dividing by $t_j$ and using (3.4) yields $(Hw)\cdot b=0$. For a symmetric rank-one operator the image is spanned by $Hw$, and its orthogonal complement in $e^\perp$ is its kernel. Thus $Hb=0$, contradicting $b\cdot Hb<0$. Therefore $H$ is invertible.

Now prescribe any unit $b_0\in e^\perp$, choose a nonzero $v\in e^\perp$ perpendicular to $b_0$, and put $w=H^{-1}v/\|H^{-1}v\|$. The same limiting argument supplies a unit companion $b$ of $e$ perpendicular to $Hw$, hence to $v$. Inside the two-dimensional plane $e^\perp$ the only possibilities are $b=\pm b_0$. Independence is unaffected by sign, so $b_0$ is a companion. This is the step that uses $p=3$.

For any $z\in e^\perp\setminus\{0\}$ apply independence to $z/\|z\|$ and rescale. We obtain $\phi(se+z)=\phi(se)\phi(z)$ for all $s\in\R$ and $z\in e^\perp$, including $z=0$. The left side is the joint characteristic function of $e^\top X$ and $P_{e^\perp}X$ at $(s,z)$, since $z\cdot P_{e^\perp}X=z\cdot X$. The right side is the product of their marginals. Thus the scalar is independent of the entire plane projection.
\end{proof}

\begin{theorem}[The finite-second-moment case in dimension three]\label{thm:3d-finite}
A full-affine-dimensional three-dimensional vector with finite second moments satisfying Rao's condition is, up to an invertible affine transformation, of the form $(U,G_1,G_2)$, where $(G_1,G_2)\sim N(0,I_2)$ is independent of $U$.
\end{theorem}

\begin{proof}
If the whitened $X$ is Gaussian, its coordinates in any orthonormal basis are independent standard normals. Otherwise Proposition~\ref{prop:3dmax} gives $U=e^\top X$ and $Z=P_{e^\perp}X$ such that $U$ is non-Gaussian and $U\ind Z$. For a unit $w\in e^\perp$, the space $\operatorname{span}(e,w)$ is a hyperplane in $\R^3$. Proposition~\ref{prop:hyperplane} supplies real $\alpha,\beta$ with $\alpha^2+\beta^2=1$ such that $\alpha U+\beta w^\top Z$ is standard Gaussian; here $w^\top Z=w^\top X$. If $\alpha\neq0$ and $\beta=0$, $U$ would be Gaussian. If $\alpha\beta\neq0$, the two summands are independent, and Cram\'er's Gaussian decomposition theorem [4] says that each summand of an independent sum with a nondegenerate Gaussian law is itself Gaussian (possibly constant). This again contradicts the choice of $U$. Thus $\alpha=0$ and $w^\top Z$ is standard Gaussian. As $w$ ranges over all unit vectors of the plane, the characteristic function of $Z$ on that plane is $z\mapsto e^{-\|z\|^2/2}$. Its coordinates $G_1,G_2$ in an orthonormal basis therefore have law $N(0,I_2)$, as claimed.
\end{proof}

\section{Dimension three with infinite second moment}

Throughout this section $X$ has full affine dimension in $\R^3$, satisfies Rao's condition, and obeys $\E\|X\|^2=\infty$. We first construct a plane in the space of coefficients that contains a companion for every direction. The bivariate theorem then determines the projection onto this plane. A final change of the remaining coordinate produces independence from the whole plane.

\begin{lemma}[A plane containing companions]\label{lem:plane}
There is a two-dimensional linear subspace $W\subset\R^3$ such that for every $a\neq0$ one can find a unit vector $b\in W$ with $a^\top X\ind b^\top X$.
\end{lemma}

\begin{proof}
Let $S^2=\{u\in\R^3:\|u\|=1\}$. For $R>0$ set
\[
m_R=\min(\|X\|^2,R^2),\quad L_R=\E m_R,\quad
\mu_R(E)=\frac{\E\bigl[m_R\,\mathbf 1_{\{X/\|X\|\in E\}}\bigr]}{L_R},\quad E\subset S^2 \text{ Borel}.
\]
At $X=0$ choose any direction, as the weight is then zero. Full affine dimension implies $L_R>0$, and monotone convergence gives $L_R\to\infty$. Each $\mu_R$ is a probability measure on $S^2$. The space $S^2$ is compact and metrizable, so for some integer sequence $R_j\to\infty$ the measures $\mu_{R_j}$ converge weakly to a probability measure $\mu$. Fix this subsequence before considering any pair of directions.

Take any unit directions $a,b$ for which $A=a^\top X$ and $B=b^\top X$ are independent. The function $q_{a,b}(u)=\min(|a^\top u|^2,|b^\top u|^2)$ is nonnegative and continuous. It satisfies
\begin{equation}
\int_{S^2} q_{a,b}\,d\mu_R \le \frac{\E\min(A^2,B^2,R^2)}{L_R}.
\tag{4.1}
\end{equation}
For $X\neq0$ the weighted integrand has the form
\[
m_R\,q_{a,b}(X/\|X\|)=\min(A^2,B^2)\min(1,R^2/\|X\|^2).
\]
This is at most $\min(A^2,B^2)$, and also at most $R^2$ since $|A|,|B|\le\|X\|$. Both sides vanish at $X=0$ before taking expectations. By the tail-integral formula and independence,
\[
\E\min(A^2,B^2,R^2)=\int_0^{R^2}\mathbb{P}(A^2>t)\mathbb{P}(B^2>t)\,dt.
\]
Given $\epsilon>0$, choose $T$ such that $\mathbb{P}(B^2>t)\le\epsilon$ for $t\ge T$. The integrand is bounded by $1$ on $[0,T]$ and by $\epsilon\mathbb{P}(\|X\|^2>t)$ above $T$. Hence the last integral is at most
\[
T+\epsilon\int_0^{R^2}\mathbb{P}(\|X\|^2>t)\,dt=T+\epsilon L_R.
\]
Divide by $L_R$, let $R\to\infty$, and then let $\epsilon$ tend to zero. Weak convergence in (4.1) gives $\int q_{a,b}\,d\mu=0$. A positive value of $q_{a,b}$ on the support of $\mu$ would give a neighborhood of positive measure on which $q_{a,b}$ has a positive lower bound. Consequently
\begin{equation}
\operatorname{supp}\mu\subseteq a^\perp\cup b^\perp.
\tag{4.2}
\end{equation}
The complements in (4.2) are Euclidean orthogonal complements in coefficient space. No covariance is being used.

Choose $h\in\operatorname{supp}\mu$ and let $W=h^\perp$. The support is nonempty and $h$ has unit norm, so $W$ is a plane. If $a\notin W$, then $h\notin a^\perp$. Relation (4.2), applied after normalizing $a$, implies $h\in b^\perp$ for every unit companion $b$ of $a$. Thus all these companions lie in $W$. Now let $0\neq a\in W$, and set $a_n=a+h/n$. Each $a_n$ lies outside $W$, and Rao's condition supplies a unit companion $b_n$ in $W$. By compactness of the unit circle in $W$, some subsequence converges to a unit vector $b\in W$. Closedness of the companion relation (Lemma~\ref{lem:closed}) gives $a^\top X\ind b^\top X$.
\end{proof}

\begin{proposition}[Splitting in the infinite-second-moment case]\label{prop:inf}
Under the assumptions of this section, an invertible affine transformation takes $X$ to $(U,G)$, where $G\sim N(0,I_2)$ and $U\ind G$.
\end{proposition}

\begin{proof}
Let $w_1,w_2$ be an orthonormal basis of $W$, and define the column vector $Z=(w_1^\top X,w_2^\top X)^\top$. Each nonzero linear form in $Z$ is a projection along a coefficient vector in $W$. By Lemma~\ref{lem:plane} it has a nonzero companion in the same plane, hence $Z$ itself satisfies the bivariate Rao condition. It has full affine dimension, since a constant nonzero-coefficient projection of $Z$ would also be one of $X$. Proposition~\ref{prop:2d} now gives a nonsingular bivariate Gaussian distribution for $Z$. Set $m=\E Z$, $\Sigma=\operatorname{Cov}(Z)$, $G=\Sigma^{-1/2}(Z-m)$ and $Y=h^\top X$. The vectors $h,w_1,w_2$ form a basis and $\Sigma$ is positive definite. Thus $(Y,G)$ is an invertible affine image of $X$, with $G\sim N(0,I_2)$. Each linear form with coefficients in $W$ is a linear form in $G$ plus a constant. Accordingly, for every $(s,y)\neq0$ the form $sY+y^\top G$ has a companion $b^\top G$ with $\|b\|=1$. Here we used invariance of independence under translations and nonzero rescalings of individual forms.

For real $s$ and $y\in\R^2$ define
\[
\Phi_s(y)=\E e^{i(sY+y^\top G)},\qquad f_s(y)=|\Phi_s(y)|^2.
\]
For a multi-index $\alpha=(\alpha_1,\alpha_2)$ of total order $|\alpha|=\alpha_1+\alpha_2\le2$, differentiation under the expectation gives
\[
\partial_y^\alpha\Phi_s(y)=\E\bigl[(iG_1)^{\alpha_1}(iG_2)^{\alpha_2}e^{i(sY+y^\top G)}\bigr].
\]
The absolute value of the product of the $G$ factors is bounded by $1+\|G\|^2$, so dominated convergence justifies these continuous derivatives. The difference from the same derivative at $s=0$ has modulus at most $\E[(1+\|G\|^2)|e^{isY}-1|]$, uniformly in $y$. This bound tends to zero by dominated convergence, with majorant $2(1+\|G\|^2)$. Applying the product rule to $\Phi_s\Phi_s$ proves $f_s\to f_0=e^{-\|y\|^2}$ uniformly, together with all derivatives of order at most two, on each compact ball. This step only differentiates in $y$; it requires no moment of $Y$.

Fix $0<\rho<1/\sqrt2$. For $\|y\|\le\rho$,
\[
\nabla^2 f_0(y)=e^{-\|y\|^2}(4yy^\top-2I_2).
\]
Its quadratic form at any unit vector is at most $-e^{-\rho^2}(2-4\rho^2)<0$. Moreover, $f_0(0)=1>e^{-\rho^2}=\max_{\|y\|=\rho}f_0(y)$. By the convergence just proved, we may fix a sufficiently small $s\neq0$ for which the Hessian of $f_s$ is negative definite throughout the closed ball and $f_s(0)>\max_{\|y\|=\rho}f_s(y)$. A maximizing point $y^*$ in the closed ball is therefore an interior point. Its gradient is zero, and its Hessian $H^*=\nabla^2f_s(y^*)$ is invertible.

If the unit vector $b$ supplies a companion $b^\top G$ for $sY+y^\top G$, then $b^\top G\sim N(0,1)$. Evaluate the joint characteristic function of the two independent forms at $(1,t)$ and take the squared modulus to obtain
\begin{equation}
f_s(y+tb)=f_s(y)e^{-t^2}\qquad(t\in\R).
\tag{4.3}
\end{equation}
Its derivative at zero gives $\nabla f_s(y)\cdot b=0$.

Let $b_0\in\R^2$ be any unit vector. Take $0\neq q\perp b_0$, let $v=H_*^{-1}q$, and set $y_n=y^*+v/n$. Because $\nabla f_s(y^*)=0$, differentiating the gradient gives $n\nabla f_s(y_n)\to H_*v=q$. For each $n$ choose a unit companion $b_n$ in the $G$-plane for the form $sY+y_n^\top G$. Equation (4.3) implies $\nabla f_s(y_n)\cdot b_n=0$. Extract a subsequence with $b_n\to b$. Then $q\cdot b=0$, and in two dimensions this forces $b=\pm b_0$. Apply Lemma~\ref{lem:closed} to the independent forms along this subsequence. It gives $sY+y^*{}^\top G\ind b_0^\top G$; thus independence itself passes to the limit, in addition to the derivative identity.

Put $U=sY+y^*{}^\top G$. For any $z\neq0$ take $b_0=z/\|z\|$ to see that $U\ind z^\top G$. Consequently, for all $t\in\R$, $z\in\R^2$, including $z=0$, we have
\[
\E e^{i(tU+z^\top G)}=(\E e^{itU})(\E e^{iz^\top G}).
\]
This is the joint characteristic-function criterion for $U\ind G$. Since $s\neq0$, the linear change from $(Y,G)$ to $(U,G)$ is invertible. Full affine dimension ensures that $U$ is nonconstant.
\end{proof}

\paragraph{Completion of Theorem~\ref{thm:3d}.}
Full dimension is preserved by every invertible affine map. For a full-dimensional solution of (R), either $\E\|X\|^2<\infty$ or $\E\|X\|^2=\infty$. In the first case apply Theorem~\ref{thm:3d-finite}; in the second apply Proposition~\ref{prop:inf}. In both cases the scalar factor is nonconstant by full dimension. Conversely, every product described in Theorem~\ref{thm:3d} satisfies (R) by Section~2, and every law supported in a proper affine subspace has a constant companion.

\begin{remark}[The choice of the block matters]\label{rem:block}
Let $G_1,G_2$ be independent standard Gaussians and $Y$ an independent symmetric random sign. The vector $(G_1,Y,G_2)$ has the independent splitting $G_1\ind(Y,G_2)$, whose indicated two-dimensional block is not Gaussian. Yet $Y\ind(G_1,G_2)$ is the splitting in Theorem~\ref{thm:3d}. The theorem asserts the existence of an appropriate choice. The two arguments above identify such a choice.
\end{remark}

\section{An indecomposable example and its four-dimensional fibers}

For each $p\ge4$, put
\[
A=\operatorname{diag}(I_2,-I_{p-2}),\qquad Q(x)=x^\top Ax,\qquad 0<\epsilon<1.
\]
Let $S$ be uniform on $\{-1,1\}$ and conditionally on $S$ let $X$ be centered Gaussian with covariance $I+\epsilon S A$. Their eigenvalues are $1+\epsilon$ and $1-\epsilon$, both positive. A Gaussian mixture means that one first selects the component using $S$ and then samples from that component. The unconditional density is positive everywhere and the unconditional covariance is $I$. Averaging the two conditional characteristic functions gives
\begin{equation}
\phi(x)=\exp(-\|x\|^2/2)\cosh(\epsilon Q(x)/2).
\tag{5.1}
\end{equation}
This function is strictly positive on real coefficient space and its real logarithm is real analytic there.

\begin{proposition}\label{prop:5.1}
The projections along $a,b$ are independent if and only if
\[
a^\top b=0,\qquad a^\top A b=0,\qquad Q(a)Q(b)=0.
\]
\end{proposition}

\begin{proof}
The first condition is necessary by covariance. Put $r=Q(a)$, $q=Q(b)$, $d=a^\top Ab$. The homogeneous degree-four part of $\log\phi(sa+tb)$ is $\epsilon^2(rs^2+2dst+qt^2)^2/8$, by $\log\cosh z=z^2/2+O(z^4)$. Independence makes its mixed coefficients vanish, giving $rd=qd=0$ and $rq+2d^2=0$. If $d\neq0$, then $r=q=0$, which contradicts the last identity. Thus $d=rq=0$.

Conversely, $a^\top b=0$ separates the Gaussian exponential in (5.1). The remaining factor has argument $\epsilon(rs^2+qt^2)/2$ and at most one of $r,q$ is nonzero. It therefore factors exactly, proving independence for all $s,t$.
\end{proof}

Given $a=(u,v)$, choose unit vectors $w\perp u$ in $\R^2$ and $z\perp v$ in $\R^{p-2}$. These choices exist also when a block of $a$ is zero. Setting $b=(w,z)$ gives $a^\top b=a^\top Ab=Q(b)=0$, so every direction has a companion.

In dimension four, let $J(x_1,x_2)=(-x_2,x_1)$. The projective fiber identifies any two nonzero companions differing by a nonzero scalar. Thus $[b]=\{tb:t\neq0\}$ denotes a line through the origin. Write $a=(u,v)$ and $b=(w,z)$. The equations $a^\top b=a^\top Ab=0$ give $u^\top w=v^\top z=0$ separately. When $u,v\neq0$ and $\|u\|\neq\|v\|$, $Q(a)\neq0$ also requires $\|w\|=\|z\|$; hence the fiber consists of exactly the two points
\[
[(Ju/\|u\|,\pm Jv/\|v\|)].
\]
These conditions on $u,v$ define an open dense set of directions. When $\|u\|=\|v\|>0$, the vectors $a,Aa$ are independent, so the companions together with zero form the two-dimensional plane $a^\perp\cap(Aa)^\perp$, with projectivization $\R P^1$. Here $\R P^1$ is the space of lines in a real plane. When $v=0$ and $u\neq0$, the fiber is the projectivization of $w\in u^\perp$, $\|w\|^2=\|z\|^2$ in a three-dimensional space. This is a nonsingular real projective conic, since its gradient can vanish only at the zero vector, and the form has signature $(1,2)$; the case $u=0$ is obtained by swapping the blocks.

\begin{theorem}\label{thm:5.2}
For every $p\ge4$, the law (5.1) admits no splitting into two nonzero independent blocks after an invertible affine transformation.
\end{theorem}

\begin{proof}
Let $U,V$ be the spans of the coefficient rows of two such blocks. They are complementary since the transformation is invertible. By covariance $I$, cross-block independence implies $u^\top v=0$ for all $u\in U$, $v\in V$, hence $V=U^\perp$. Proposition~\ref{prop:5.1} also gives $u^\top Av=0$ and $Q(u)Q(v)=0$. The first identity and symmetry of $A$ imply that $A$ preserves both $U$ and $V$. The second implies that $Q$ vanishes identically on at least one of them, denoted $W$; otherwise taking a point where $Q$ is nonzero in each block contradicts the identity. Polarizing $Q|_W=0$ gives $x^\top Ay=0$ for all $x,y\in W$. Thus $AW\subset W^\perp$ and $AW\subset W$, giving $AW=0$. This contradicts invertibility of $A$ and $W\neq0$. Together with the construction and the three cases for the fibers this proves Theorem~\ref{thm:main4}.
\end{proof}

Even a fixed marginally Gaussian subspace cannot supply companions for all directions in the four-dimensional example. Indeed (5.1) shows that a subspace $W$ has Gaussian marginal exactly when $Q|_W=0$: the covariance there is the identity and $\cosh(t)=1$ for real $t$ exactly when $t=0$. For $(w,z)\in W$ this gives $\|w\|=\|z\|$. The projection to $w$ is injective, and the resulting map $w\mapsto z$ is a linear isometry on its domain. Extending orthonormal bases extends it to some $O\in O(2)$, so $W\subset\{(w,Ow)\}$. For $a=(e_1,2Oe_2)$, Proposition~\ref{prop:5.1} gives $w\perp e_1,e_2$ for any companion in this graph; only $w=0$ is possible.

\section{All common-mean two-component Gaussian mixtures}

Suppose the two components have the same mean, weights $\lambda,1-\lambda$ with $0<\lambda<1$, and positive definite total covariance. The component covariances may be singular. After centering and whitening write their difference as $A=\Sigma_1-\Sigma_2$. Since $\lambda\Sigma_1+(1-\lambda)\Sigma_2=I$, they equal $I+(1-\lambda)A$ and $I-\lambda A$. Write $E_+,E_-,K$ for the subspaces spanned respectively by the orthonormal eigenvectors with positive, negative and zero eigenvalues, of dimensions $r,s,k$. The spectrum here refers to the matrix after whitening.

\begin{theorem}\label{thm:6.1}
For $p\ge2$, if $A=0$ the mixture is Gaussian and satisfies Rao's condition. For $A\neq0$ it satisfies Rao's condition precisely in the following cases:
\begin{enumerate}
\item $k\ge2$;
\item $k=1$ and $r,s\ge2$;
\item $k=0$ and $r,s\ge2$, with $A|_{E_+}$ scalar when $r=2$ and $A|_{E_-}$ scalar when $s=2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\xi$ take $1-\lambda$, $-\lambda$ with probabilities $\lambda$, $1-\lambda$, and put $Q(x)=x^\top Ax$. The characteristic function is $e^{-\|x\|^2/2}\E e^{-\xi Q(x)/2}$. Since $\E\xi=0$ and $\operatorname{Var}(\xi)>0$, $\log\E e^{-\xi y/2}=\operatorname{Var}(\xi)y^2/8+O(y^3)$. The same quadratic and quartic coefficients used in Proposition~\ref{prop:5.1} again give $b\perp a$, $b\perp Aa$ and $Q(a)Q(b)=0$ as necessary conditions. Conversely these three conditions separate the Gaussian exponential and make the argument of the expectation depend on only one of the two scalar parameters, giving sufficiency.

If $k\ge2$, choose $0\neq b\in K\cap a^\perp$ for every $a$. Suppose $k=1$, $r,s\ge2$, and write $a=a_++a_-+a_0$ for its spectral decomposition. If $a_0=0$, choose a nonzero $b\in K$. Otherwise choose nonzero $b_+\in E_+$ perpendicular to $Aa_+$ and $b_-\in E_-$ perpendicular to $Aa_-$. Their quadratic forms have opposite signs, so rescale $b_-$ until $Q(b_+)+Q(b_-)=0$. Select $b_0\in K$ with $a_0^\top b_0=-a^\top(b_++b_-)$, possible since $a_0\neq0$. Their sum satisfies all three conditions. In case 3, in each sign space of dimension at least three take a nonzero $b_\pm$ perpendicular both to $a_\pm$ and to $Aa_\pm$. In a two-dimensional sign space the two constraints are proportional by the scalar restriction, leaving the same choice. Rescale the two vectors to cancel their quadratic forms. Their sum is a nonzero companion.

For necessity assume $k\le1$. If the nonzero spectrum has only one sign, take $a$ to be a nonzero eigenvector, plus a nonzero kernel component when $k=1$. Then $Q(a)\neq0$ forces $Q(b)=0$, whence $b\in K$, but $b\perp a$ forces $b=0$. If both signs occur and one sign space has dimension one, take $a$ to be a nonzero eigenvector in that space, again adding a nonzero kernel component when $k=1$. Orthogonality to $Aa$ first removes the component of $b$ in that sign space, and $Q(b)=0$ then removes its opposite-sign component. Once again $b=0$. Finally, if $k=0$ and the restriction to a two-dimensional sign space is nonscalar, take $a$ there with nonzero components in both eigenspaces. Then $a,Aa$ span that sign space; hence any companion lies in the opposite, definite, sign space. The condition $Q(a)Q(b)=0$ again forces $b=0$. This proves necessity.
\end{proof}

If the total covariance is singular, a nonzero coefficient has zero variance and gives a constant projection. A mixing weight zero gives a single Gaussian law. Thus these boundary cases are covered separately.

\section{Infinitely divisible distributions}

A law is infinitely divisible if it is an $n$-fold convolution power of a probability law for every positive integer $n$. Write $(\gamma,C,\nu)$ for its L\'evy triplet: $\gamma$ is a drift for a fixed truncation convention, $C$ is the covariance of the Gaussian part, and $\nu$ is its L\'evy measure on $\R^p\setminus\{0\}$. In particular $C$ is defined even when the covariance of $X$ does not exist. For the truncation $x\,\mathbf 1_{\{\|x\|\le1\}}$, the precise representation is
\begin{equation}
\log\phi_X(t)=i\gamma^\top t-\tfrac12 t^\top Ct+\int_{\R^p\setminus\{0\}}\bigl(e^{it^\top x}-1-it^\top x\,\mathbf 1_{\{\|x\|\le1\}}\bigr)\,\nu(dx).
\tag{7.1}
\end{equation}
Here the logarithm is the continuous characteristic exponent equal to zero at the origin, $C$ is positive semidefinite, and $\int\min(1,\|x\|^2)\nu(dx)<\infty$. This last bound and the second-order subtraction near zero make the integral converge. We use the classical existence and uniqueness of this representation [11].

\begin{theorem}\label{thm:7.1}
For $p\ge2$, a full-dimensional infinitely divisible law satisfies Rao's condition exactly when it admits a Gaussian independent factor of dimension at least two, after an invertible linear transformation. The entire vector may be Gaussian. No moment assumption is imposed.
\end{theorem}

\begin{proof}
Define $W=\{w:w^\top x=0\text{ for $\nu$-almost every }x\}$. This is a linear subspace. Each $w^\top X$, $w\in W$, has zero L\'evy measure and Gaussian variance $w^\top Cw$. If $w\neq0$ this variance is positive, since otherwise the projection would be constant. For two coefficients $a,b$, the Gaussian cross-covariance of their projected pair is $a^\top Cb$. The L\'evy measure of the pair is the pushforward of $\nu$ by $x\mapsto(a^\top x,b^\top x)$ with the origin removed. Uniqueness in the L\'evy--Khintchine formula shows that the components are independent exactly when the Gaussian cross-covariance vanishes and the joint L\'evy measure is supported on the coordinate axes [11, 12].

The exponent of a product law is a sum of one-variable exponents, hence has exactly the two axial jump measures and no cross term; conversely those restrictions split the exponent, including its linear drift. The support condition amounts to $\nu\{x:a^\top x\neq0,\ b^\top x\neq0\}=0$.

For each fixed $x\neq0$, the sphere of directions perpendicular to $x$ has surface measure zero. Tonelli's theorem for the sphere measure and the sigma-finite measure $\nu$ therefore gives $\nu(a^\perp)=0$ for almost every unit $a$. Every companion of each such $a$ must belong to $W$. Thus $W\neq0$ under Rao's condition. If $W=\R w$, then $Cw\neq0$ since $w^\top Cw>0$, and almost every $a$ has $a^\top Cw\neq0$. Such an $a$ has no companion in $W$, a contradiction. Hence $\dim W\ge2$.

Let $V=(CW)^\perp$. For $w\in W$, $Cw=0$ implies $w^\top Cw=0$ and thus $w=0$, so $\dim CW=\dim W$. If $w\in W\cap V$, then $w^\top Cw=0$ since $w\perp CW$; thus $w=0$. These dimension identities give $\R^p=W\oplus V$. Taking a finite basis in the definition of $W$ shows that $\nu$ is concentrated on $W^\perp$. For $w\in W$, $v\in V$, the quadratic term of the characteristic exponent splits since $w^\top Cv=0$. The jump integral for $w+v$ depends only on $v$, since $w^\top x=0$ for $\nu$-almost every $x$, and the drift term is linear. Therefore $\phi(w+v)=\phi(w)\phi(v)$. Using bases of $W,V$ as the rows of the change of coordinates proves independence with a nondegenerate Gaussian $W$-block. Conversely, given an independent Gaussian block $G$ of dimension at least two and covariance $\Gamma$, write any coefficient as $(u,v)$. Some $w\neq0$ satisfies $u^\top\Gamma w=0$. Then $w^\top G$ is independent of $u^\top G$ and the pair is independent of the other block. This supplies a companion of $(u,v)$.
\end{proof}

\section{Related results and the scope of the classification}

Rao's Problem~3 asks how many prescribed independent pairs are needed to force multivariate normality [1]. In dimension at least three, no finite list of prescribed orthogonal pairs suffices. This follows from Manjunath and Parthasarathy [6]: given a finite collection of hyperplanes, they construct a non-Gaussian law with the standard Gaussian marginal on each. Embed the span of each prescribed pair in one such hyperplane. The projected pair is then jointly Gaussian and uncorrelated, hence independent. In the other direction, a countable dense set of orthogonal unit pairs suffices: the characteristic-function factorization passes to every orthogonal pair by continuity, and Rao's Theorem~1 gives multivariate normality. These statements concern prescribed pairs, in contrast to the varying companions in Problem~2.

The geometry of Gaussian projections also occurs in the work of Hamedani and Tata [7], Shao and Zhou [8], and Cuesta-Albertos, Fraiman and Ransford [9]. For example, Shao and Zhou show that for a non-Gaussian vector with a Lebesgue density the set of Gaussian directions has zero spherical measure. In our four-dimensional mixture this set is precisely the quadratic cone $Q=0$. Its intersection with the sphere has zero surface measure, yet every hyperplane contains a nonzero point of the cone. Indeed such a hyperplane meets each two-dimensional sign space in at least one line; adding vectors of equal length from the two lines gives a point on the cone.

Finite multivariate Gaussian mixtures are identifiable under the classical result of Yakowitz and Spragins [10]. The fixed-pair independence criterion for infinitely divisible vectors is also classical [11, 12]; Sclove [13] studied tests of independence for fixed components. Here the existence of a companion for every coefficient direction produces the dimensional restriction on one fixed independent Gaussian factor. The model-specific conclusions do not classify all four-dimensional laws. Theorem~\ref{thm:5.2} gives an example and Theorems~\ref{thm:6.1} and~\ref{thm:7.1} give complete criteria under their respective hypotheses.

In the same ICM address, Problem~4 starts with a sequence of independent vectors. Zinger's infinite-linear-statistic result [5] concerns that different hypothesis.

A targeted bibliographic and citation search, including the ICM report, did not identify an earlier statement with the same hypotheses and the same three-dimensional conclusion. The related 1975 book chapter of Rao [2] could be verified bibliographically but not checked in full text. No historical priority is asserted here.

\paragraph{Acknowledgment of AI assistance.}
OpenAI's Codex assisted in developing and checking proof arguments, drafting and translating the manuscript, and locating bibliographic sources.

\end{document}